\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15586A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={One Circle, Unfolded: Critical Plabic Tilings and a Distance Rule for Weak Separation}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Gr}{\mathrm{Gr}}

\newcommand{\cC}{\mathcal C}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\lt}{\tilde\lambda}
\newcommand{\Lt}{\tilde\Lambda}
\renewcommand{\Im}{\operatorname{Im}}
\graphicspath{{figures/}}
\pdftrailerid{}
\newtheoremstyle{plainer}{6pt}{4pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{plainer}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{parts}{\begin{enumerate}\setlength{\itemsep}{1pt}}{\end{enumerate}}
\title{One Circle, Unfolded\\[6pt]\large Critical plabic tilings and a distance rule for weak separation}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent Take $n$ points on the unit circle in the complex plane. Adding them up, $k$ at a time, draws a flat sheet of black and white facets, the plabic tiling of Oh, Postnikov and Speyer. Multiplying them instead folds the sheet flat along all its creases, and then every corner lies on one circle. We follow the sheet from the folded to the open position through four dimensions. Every facet stays in a circle of radius $1$, and no two corners come closer. This last property has a converse. Two sets of $k$ labels are weakly separated exactly if, wherever the points are, the two corners are at least as far apart on the open sheet as on the folded one. The proof uses the Schwarz--Pick lemma. Now give weights to all sets of $k$ labels, made from the minors of a totally positive matrix. Then the corners have the same weighted spread around their center of mass, whether they are open or folded. This is the equation of the two-dimensional Toda lattice. The sheets are those of Galashin's critical varieties. From the edge of such a sheet we read off a point of the momentum amplituhedron, with positive external data made from the same points on the circle. Finally, we find energies that depend on the points but not on the tiling. One of them is the sum of the radii of the inscribed circles when all facets of one color are cut into triangles.
\end{abstract}

\section{The sheet}\label{sheetsec}

Take points $v_1,\dots,v_n$ in this order around the unit circle, $v_j=e^{2i\theta_j}$ with $\theta_1<\dots<\theta_n<\theta_1+\pi$. We count labels modulo $n$, with $\theta_{j+n}=\theta_j+\pi$. A set $S$ of labels has two places in the complex plane:
\[
\text{open, at }\ x_S=\sum_{j\in S}v_j,\qquad\text{and folded, at }\ y_S=\prod_{j\in S}v_j .
\]
Let $2\le k\le n-2$. Two sets $S$ and $T$ of $k$ labels are \emph{weakly separated} if a chord of the circle separates the points that belong only to $S$ from those that belong only to $T$. Let $\cC$ be a largest collection of sets of $k$ labels, any two of them weakly separated. Oh, Postnikov and Speyer \cite{OPS} showed that $\cC$ has $k(n-k)+1$ sets, and that the points $x_S$ are the corners of a tiling of a convex $n$-gon, called a \emph{plabic tiling} (Figure~\ref{sheet}, right). We write $S+a$ and $S-a$ for $S\cup\{a\}$ and $S\setminus\{a\}$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item A set $K$ of $k-1$ labels gives a white facet. Its corners are the sets $K+a$ that are in $\cC$.
\item A set $L$ of $k+1$ labels gives a black facet. Its corners are the sets $L-a$ that are in $\cC$.
\item If there are fewer than three such corners, there is no facet.
\end{itemize}
A crease from $K+a$ to $K+b$ has the white facet $K$ on one side and the black facet $K+a+b$ on the other. The outer corners are the sets of $k$ neighboring labels.

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{sheet}
\caption{A sheet with $n=7$ and $k=3$, all at one scale. The numbers are the labels of each corner. Left: folded flat, all corners lie on one circle, which carries every facet. Right: open, each facet has its own circle of the same size; two are drawn. Middle: half open, the sheet lies in $\R^4$, and we see its shadow on a plane.}\label{sheet}
\end{figure}

Galashin uses these tilings in the theory of critical varieties \cite{GalashinC}, so we call the open sheet a \emph{critical sheet}. It is noted there that all facets of this sheet are inscribed in circles of one size, and that it folds to something small \cite[Section~10.7]{GalashinC}. Here is the folded sheet in full, and the way from it to the open one.

\begin{theorem}[One circle, unfolded]\label{unfold}
\begin{parts}
\item Folding the open sheet flat along all its creases gives the folded places $y_S$, up to a motion of the plane. White facets are turned, and black facets are turned over.
\item On the open sheet, the facet $F$ is inscribed in a circle of radius $1$ with center $x_F$. On the folded sheet all these circles are the unit circle.
\item Put the corner $S$ at $(\cos s\;y_S,\ \sin s\;x_S)$ in $\C^2=\R^4$. As $s$ grows from $0$ to $\pi/2$, the sheet goes from the folded to the open position, and all facets keep their shape. In its own plane, the facet $F$ stays inscribed in a circle of radius $1$, with center $(0,\ \sin s\;x_F)$.
\item On the way, the two facets at every crease make the same angle, $2s$.
\end{parts}
\end{theorem}
\begin{proof}
For a corner $S=K+a$ of a white facet, $x_S-x_K=v_a$ and $y_S=y_Kv_a$. For a corner $S=L-a$ of a black facet, $x_S-x_L=-v_a$ and $y_S=y_L\overline{v_a}$. All these numbers have length $1$, which is (b). So $y_S=y_K\,(x_S-x_K)$ on a white facet, and this is a rotation. On a black facet $y_S=-y_L\,\overline{(x_S-x_L)}$, a reflection. The paper is turned over at every crease, which is (a).

(c) Two corners of one facet are equally far apart in $x$ and in $y$. So their distance on the way is the same too, because $\cos^2s+\sin^2s=1$. The plane of the white facet $K$ consists of the points $(\cos s\;y_K\zeta,\ \sin s\,(x_K+\zeta))$ with $\zeta\in\C$. This is a copy of $\C$ without distortion, the corner $K+a$ is at $\zeta=v_a$, and the center is at $\zeta=0$. For a black facet, take $(\cos s\;y_L\overline\zeta,\ \sin s\,(x_L-\zeta))$ instead, and the corner $L-a$ is again at $\zeta=v_a$.

(d) Let the unit vector $u$ be the direction of a crease on the open sheet, and $u'$ its direction on the folded one. Folding takes the direction $iu$ across the crease to $iu'$ in the white facet, which is turned, and to $-iu'$ in the black facet, which is turned over. On the way, these two directions are
\[
(i\cos s\;u',\ i\sin s\;u)\qquad\text{and}\qquad(-i\cos s\;u',\ i\sin s\;u) .
\]
One of them points into its facet, and the other one points out of its facet. On the open sheet this is clear, and it does not change on the way. So the angle between the facets has the cosine $\cos^2s-\sin^2s=\cos2s$.
\end{proof}

Every sheet that folds flat along all its creases can be opened like this, with its folded and its open places side by side as in (c), and the proof of (d) holds for all of them. This kind of motion is due to Alexander \cite{Alexander}; see also \cite{BC}. What is special here is the single circle. There is an interactive version of Figure~\ref{sheet} online.\footnote{\url{https://learnedresponselabs.github.io/explainers/one-circle-unfolded/}}

\section{One radius means critical}

Take any sheet that folds flat, fold it, and push a needle through all layers. Unfolded, the sheet has one hole for each facet (or for the plane that the facet lies in). A corner is equally far from the holes of all the facets around it, namely as far as the folded corner is from the needle \cite[Lemma~2.3]{CLR}. In general, this length is different for each corner. On a critical sheet the needle can go through the common center, and then all lengths are $1$. Conversely, if all lengths are $1$, the drawing comes from one unit vector for each label, apart from some degenerate drawings. These vectors need not be in order around the circle.

\begin{proposition}[One radius means critical]\label{radius}
Draw the corners of $\cC$, and one more point for each facet, its \emph{stage}, anywhere in the plane, so that every corner has distance $1$ from the stages of its facets. Suppose that at no crease the two ends fall together, and that the two stages of a crease fall together only if its ends are at distance $2$. Then there are unit vectors $w_1,\dots,w_n$ such that, up to a shift of the whole drawing, each corner $S$ is at $\sum_{j\in S}w_j$.
\end{proposition}
\begin{proof}
Let a crease have the ends $S=K+p$ and $T=K+q$ and the facets $K$ and $L=K+p+q$. Both stages have distance $1$ from both ends, so the four points form a rhombus, which is flat if the ends are at distance $2$. Hence the vector from the stage of $K$ to $S$ equals the vector from $T$ to the stage of $L$. Since $S=K+p$ and $T=L-p$, both vectors belong to the label $p$. We take them outward from a white stage and inward to a black one. So the vector of $p$ is the same on both sides of the crease. In each facet with a corner of this kind, the two sides at this corner lead on to the next such facets, or out of the sheet. So these facets form chains. Along the outline of the sheet, the label $p$ comes in once and drops out once. So there is one open chain, the strand of $p$, and there are no closed ones, because the plabic graph that is dual to a sheet is reduced \cite[Sections~6 and~11]{OPS}. Hence the label $p$ has one vector $w_p$ in the whole drawing. The step along an edge from $K+p$ to $K+q$ is $w_q-w_p$, and the claim follows by going from corner to corner.
\end{proof}

This is the known description of planar graphs whose facets are inscribed in circles of one size \cite{Kenyon,KS}, for plabic tilings.

\section{A rule about distances}

Weak separation is a rule about the order of the labels on the circle. It is also a rule about distances. For sets $S$ and $T$ of $k$ labels, let $m$ be the number of labels that belong only to $S$, and let
\[
\Delta(S,T)=\abs{x_S-x_T}^2-\abs{y_S-y_T}^2 .
\]

\begin{theorem}[Weak separation is a distance rule]\label{weak}
\begin{parts}
\item If $m\le1$, then $\Delta(S,T)=0$.
\item If $S$ and $T$ are weakly separated and $m\ge2$, then $\Delta(S,T)>0$.
\item If the labels that belong only to $S$ alternate around the circle with those that belong only to $T$, and $m\ge2$, then $\Delta(S,T)<0$.
\item In all other cases, $\Delta(S,T)$ is positive for some positions of the points $v_j$ in their order, and negative for others.
\end{parts}
So $S$ and $T$ are weakly separated exactly if, wherever the points are, the two corners are at least as far apart on the open sheet as on the folded one.
\end{theorem}

For $m=2$ one can see this directly. If $S$ has the labels $a$ and $b$ where $T$ has $c$ and $d$, then
\[
\Delta(S,T)=16\,\sin(\theta_a-\theta_c)\sin(\theta_a-\theta_d)\sin(\theta_b-\theta_c)\sin(\theta_b-\theta_d).
\]
The number of negative sines is even if $S$ and $T$ are separated, and odd if they alternate. For larger $m$ we know of no such product. Instead, $\Delta$ compares the slope and the height of one function at the center of the disc.

\begin{figure}[ht]\centering
\includegraphics[width=.72\linewidth]{pieces}
\caption{Why the rule holds, with three labels on each side. The function $g$ has its zeros at the points of $S$ and its poles at the points of $T$, and it is real on the circle and on the inner curves. Left: the inner curves cut the disc into pieces, and $g$ maps the middle piece one-to-one onto a half-plane. A piece smaller than the disc means a steeper function at $0$. Right: $g$ maps the whole disc three-to-one onto a half-plane, and such a function is flatter than a one-to-one map.}\label{pieces}
\end{figure}

\begin{proof}
Labels that belong to both sets change neither distance. They cancel in $x_S-x_T$, and they multiply $y_S-y_T$ by a number of length $1$. So let $S$ and $T$ be disjoint, with $m$ labels each, and forget all other points. Then (a) is clear.

\emph{One function for both distances.} Let $\omega=e^{i(\sum_S\theta_a-\sum_T\theta_b)}$ and
\[
g(z)=\omega\,\frac{\prod_{a\in S}(1-z/v_a)}{\prod_{b\in T}(1-z/v_b)} .
\]
Since $1-e^{2i\varphi}=-2i\sin\varphi\;e^{i\varphi}$, we have $g(e^{2i\tau})=\prod_S\sin(\tau-\theta_a)\big/\prod_T\sin(\tau-\theta_b)$. So $g$ is real on the unit circle. It is a rational function of degree $m$, with simple zeros at the points of $S$ and simple poles at the points of $T$. At the center $g(0)=\omega$ and $\overline{g'(0)}=\overline\omega\,(x_T-x_S)$, because $\overline{1/v_a}=v_a$. Since $\omega^2=y_S/y_T$,
\[
\abs{x_S-x_T}=\abs{g'(0)}\qquad\text{and}\qquad\abs{y_S-y_T}=\abs{\omega^2-1}=\abs{\omega-\overline\omega}=2\,\abs{\Im g(0)} .
\]
The Schwarz--Pick lemma says the following about a map $f$ from the open unit disc to an open half-plane bounded by the real line: $\abs{f'(0)}\le2\,\abs{\Im f(0)}$, with equality only if $f$ is one-to-one and onto.

(c) Between two neighboring poles on the circle $g$ has exactly one zero, and it is simple. So $g$ has opposite signs near the two ends of this arc, and it takes every real value there. There are $m$ such arcs, and $g$ takes each value only $m$ times. So $g$ is not real anywhere in the open disc, and it has no pole there. Hence it maps the disc into one of the two half-planes, and $\abs{g'(0)}\le2\,\abs{\Im g(0)}$. Equality would make $g$ one-to-one on the disc and onto the half-plane. Then it would be a M\"obius transformation, of degree $1$. So for $m\ge2$ the inequality is strict, and $\Delta(S,T)<0$.

(b) Now the zeros of $g$ lie on one arc of the circle and the poles on the complementary arc. By Rolle's theorem the derivative of $g$ vanishes between any two neighboring zeros, and the derivative of $1/g$ vanishes between any two neighboring poles. This gives $2m-2$ critical points on the circle. A rational function of degree $m$ has only $2m-2$ of them, so there are none in the open disc. In particular $g'(0)\ne0$. If $g(0)$ is real, this already gives $\Delta(S,T)>0$.

Otherwise, let $H$ be the open half-plane, above or below the real line, that contains $g(0)$. Let $U$ be the connected piece around $0$ of the set where $g$ has its values in $H$. It lies in the open disc, because $g$ is real or infinite on the circle. The map $g\colon U\to H$ is proper, and it has no critical points, so it is a covering. Since $H$ is simply connected, it is one-to-one and onto. Take a M\"obius transformation $M$ of the open disc onto $H$ with $M(0)=g(0)$, and then the inverse of $g\colon U\to H$. Together they map the disc into itself and $0$ to $0$, so by Schwarz's lemma their derivative at $0$ has absolute value at most $1$. Since $\abs{M'(0)}=2\,\abs{\Im g(0)}$, this says that $\abs{g'(0)}\ge2\,\abs{\Im g(0)}$, with equality only if $U$ is the whole disc. In that case $g$ would again have degree $1$. So for $m\ge2$ the inequality is strict, and $\Delta(S,T)>0$.

(d) If two neighboring points, one of $S$ and one of $T$, move together, then $\Delta(S,T)$ tends to its value without these two points. In an order that is neither separated nor alternating, we can remove such pairs one after the other until the order $S\,T\,S\,T$ is left, and also, with other pairs, until $S\,S\,T\,T$ is left. For the first, count the blocks of neighboring points from the same set. Their number is even, and removing a pair lowers it by $0$ or $2$, so we can remove pairs until four blocks are left. If there are still more than four points, both sets have a block with at least two points. These two blocks are neighbors, and removing a pair where they meet leaves four blocks. For the second, some block has two points, say of $S$. Keep these two, and remove pairs from the rest until only two points of $T$ are left there. With the four remaining points at the corners of a square, $\Delta$ is $-4$ in the first case and $8$ in the second. So $\Delta(S,T)$ takes both signs.
\end{proof}

There is a second way to see that $\Delta(S,T)\ge0$ in (b). Two weakly separated sets belong to a common sheet \cite[Theorem~3.3]{OPS}. The sheet is convex, so the straight line from $x_S$ to $x_T$ stays on the paper, and folding makes it a broken line of the same length. This is the known argument \cite{CLR}, \cite[(1.17)]{Galashin}.

The rule says how the sheet opens. In Theorem~\ref{unfold}(c) the squared distance of two corners is $\abs{y_S-y_T}^2+\sin^2s\;\Delta(S,T)$. So it grows all the way if the two sets differ in more than one label, and it stays the same if they differ in one. No two corners ever come closer.

\paragraph{Equal spread.} Now take all sets of $k$ labels at once, and not only those of one sheet. Separated pairs are farther apart in their open places, and alternating pairs in their folded places. For many weights the two effects cancel. Let $A$ be a real $k\times n$ matrix, and let $A_S$ be its minor with the columns $S$. Put
\[
c_S=A_S\prod_{\substack{i<j\\ i,j\in S}}\sin(\theta_j-\theta_i),\qquad w_S=\frac{c_S}{\sum_Tc_T},\qquad p=\sum_Sw_S\,x_S,\qquad q=\sum_Sw_S\,y_S .
\]
The sums run over all sets of $k$ labels from $1,\dots,n$, and we assume that $\sum_Tc_T\ne0$. If all minors $A_S$ are positive, then all weights are positive.

\begin{theorem}[Equal spread]\label{spread}
Around their centers $p$ and $q$, the open and the folded places have the same spread:
\[
\sum_Sw_S\,\abs{x_S-p}^2\;=\;\sum_Sw_S\,\abs{y_S-q}^2\;=\;1-\abs q^2 .
\]
In other words, $\sum_{S,T}w_Sw_T\,\Delta(S,T)=0$.
\end{theorem}
\begin{proof}
The second equality holds because $\abs{y_S}=1$ and the weights add up to $1$. The first one then says that
\begin{equation}\label{toda}
\sum_Sc_S\cdot\sum_Sc_S\,\abs{x_S}^2-\Bigl|\sum_Sc_S\,x_S\Bigr|^2=\Bigl(\sum_Sc_S\Bigr)^2-\Bigl|\sum_Sc_S\,y_S\Bigr|^2 .
\end{equation}
Let $A_j$ be the columns of $A$, and let $f_l=\sum_je^{2il\theta_j}A_j$ for whole and half numbers $l$. Write $[l_1,\dots,l_k]$ for the determinant of $f_{l_1},\dots,f_{l_k}$, and let $h=(k-1)/2$. By the Cauchy--Binet formula and Vandermonde's determinant,
\[
[-h,\,-h+1,\,\dots,\,h]=\sum_SA_S\,\det\bigl(e^{2il\theta_j}\bigr)_{j\in S,\;l=-h,\dots,h}=(2i)^{k(k-1)/2}\sum_Sc_S .
\]
If each term is multiplied by $x_S=\sum_{j\in S}v_j$, the result is the sum of the $k$ determinants in which one of the numbers $l$ is raised by $1$. All but one of them have two equal columns, and $[-h,\dots,h-1,h+1]$ remains. In the same way, $\overline{x_S}$ lowers one of the numbers. So the factor $\abs{x_S}^2$ gives $[-h-1,-h+1,\dots,h-1,h+1]+[-h,\dots,h]$. The factor $y_S$ raises all numbers by $1$, and $\overline{y_S}$ lowers all of them.

Let $a,b,c,d$ be the vectors $f_l$ with $l=-h-1,\,-h,\,h,\,h+1$. Write $\langle ab\rangle$ for the determinant of $a$, $b$ and the $k-2$ vectors $f_l$ with $-h<l<h$, and the same for other pairs. Up to signs that cancel, \eqref{toda} says that
\[
\langle bc\rangle\bigl(\langle ad\rangle+\langle bc\rangle\bigr)-\langle bd\rangle\langle ac\rangle=\langle bc\rangle^2-\langle cd\rangle\langle ab\rangle .
\]
This is the three-term Pl\"ucker relation $\langle ab\rangle\langle cd\rangle-\langle ac\rangle\langle bd\rangle+\langle ad\rangle\langle bc\rangle=0$.
\end{proof}

Equation \eqref{toda} is well known in another form. From here on, let all minors $A_S$ be positive. For a complex number $t$ and a whole number $m$ let $\tau_m=\sum_Sc_S\,y_S^m\exp(\overline t\,x_S+t\,\overline{x_S})$. Then
\[
\frac{\partial^2}{\partial t\,\partial\overline t}\log\tau_0=1-\frac{\tau_1\tau_{-1}}{\tau_0^2} .
\]
This is the equation of the two-dimensional Toda lattice, here with complex conjugate variables, and $\tau_0$ is the tau function of one of its solitons \cite[Section~3.5]{Hirota}. (By the same proof it holds with $\tau_m$, $\tau_{m+1}$ and $\tau_{m-1}$ in place of $\tau_0$, $\tau_1$ and $\tau_{-1}$, wherever $\tau_m\ne0$.) Up to normalization, $\tau_0$, $\tau_1$ and $\tau_{-1}$ are also the tau functions of a soliton of the Davey--Stewartson equation, at time zero \cite[Section~3.2.3]{Kodama}, \cite[Lemma~2.9]{NHPR}. With the weights that belong to $t$, the left side is the spread of the open places, and the right side is that of the folded ones. Theorem~\ref{weak} tells which pairs of terms always enter the equation with a plus sign, and which with a minus sign. For $k=2$ and $n=4$ the terms are, up to a common factor, $A_{12}A_{34}+A_{14}A_{23}-A_{13}A_{24}$.

There are sheets in these solitons, too. Multiply the columns of $A$ by $e^{rh_j}$, with generic numbers $h_j$, and let $t=rz$. If $r$ is large, one term of $\tau_0$ is much larger than all others at almost every place $z$. It belongs to the set $S$ for which the sum of $h_j+2\operatorname{Re}(\overline zv_j)$ over $j\in S$ is largest. The regions with the same $S$ form a picture that is dual to a plabic tiling with the corners $x_S$, with its facets cut into triangles \cite[Sections~7 and~8]{GPW}. This is a critical sheet. For the solitons of the equation of Kadomtsev and Petviashvili, such pictures were found by Kodama and Williams \cite{KW}. There the points $v_j$ lie on a parabola. For the two-dimensional Toda lattice and the Davey--Stewartson equation they are studied in \cite{NHPR}.

When the points move together, we meet the polynomial of the Kadomtsev--Petviashvili equation. Let $\theta_j=\varepsilon\kappa_j$, and let $\varepsilon$ go to $0$. Then
\[
\frac{\Delta(S,T)}{\varepsilon^4}\;\to\;\tfrac43\bigl(p_1^4+3p_2^2-4p_1p_3\bigr),\qquad p_j=\sum_{a\in S}\kappa_a^j-\sum_{b\in T}\kappa_b^j .
\]
With this polynomial, Hirota writes the equation in its bilinear form. (We do not claim a limit of the solutions themselves.) By Theorem~\ref{weak}, it is not negative if $S$ and $T$ are weakly separated. Here the converse is false. If $S=\{1,2,4\}$ and $T=\{3,5,6\}$, the polynomial is positive for all $\kappa_1<\dots<\kappa_6$.\footnote{Let $a<a'<a''$ be the numbers $\kappa_1,\kappa_2,\kappa_4$, and let $\alpha,\alpha',\alpha''$ be the absolute values of $\prod_{b\in T}(z-\kappa_b)$ for $z=a,a',a''$. Partial fractions show that the polynomial is a positive multiple of $\alpha\alpha'(a'-a)+\alpha\alpha''(a''-a)-\alpha'\alpha''(a''-a')$. This is positive, because $\alpha>\alpha'$ and $a''-a>a''-a'$.}

\section{The edge: a point of the amplituhedron}

The outer corners are $I_a=\{a,\dots,a+k-1\}$. The neighbors $I_a$ and $I_{a+1}$ share the labels $J_a=\{a+1,\dots,a+k-1\}$. Put
\[
\alpha_a=\sum_{j=a+1}^{a+k-1}\theta_j,\qquad\beta_a=\sum_{j=a}^{a+k}\theta_j,\qquad\lambda_a=e^{i\alpha_a},\qquad\lt_a=i\sin(\theta_{a+k}-\theta_a)\,e^{i\beta_a} .
\]
We read $\lambda=(\lambda_1,\dots,\lambda_n)$ and $\lt$ as planes in $\R^n$, each spanned by the real and the imaginary parts. A direct computation gives the sides of the sheet,
\begin{equation}\label{sides}
x_{I_{a+1}}-x_{I_a}=v_{a+k}-v_a=2\,\overline{\lambda_a}\,\lt_a,\qquad y_{I_{a+1}}-y_{I_a}=y_{J_a}(v_{a+k}-v_a)=2\,\lambda_a\lt_a .
\end{equation}

\paragraph{What we need from the theory.} A point $C$ of the nonnegative Grassmannian $\Gr_{\ge0}(k,n)$ comes from a planar bipartite graph with positive weights. For a plabic tiling, this graph has one vertex in every facet and one edge through every side. We assume that the graph is connected and satisfies the nondegeneracy condition of \cite[Theorem~1.3]{Galashin}. The graphs of plabic tilings do \cite[Lemma~4.6]{Galashin}. Suppose that a plane $\lambda$ lies in $C$ and a plane $\lt$ is orthogonal to $C$. We continue both to all whole numbers $a$ by $\lambda_{a+n}=(-1)^{k-1}\lambda_a$ and $\lt_{a+n}=(-1)^{k-1}\lt_a$. Write $\langle a\,b\rangle$ for the determinant of $\lambda_a$ and $\lambda_b$ in $\R^2=\C$, and $[a\,b]$ for that of $\lt_a$ and $\lt_b$. Suppose that all $\langle a\,a{+}1\rangle$ and $[a\,a{+}1]$ are positive, and that from $a=1$ to $a=n+1$ the vector $\lambda_a$ turns by $(k-1)\pi$ and $\lt_a$ by $(k+1)\pi$. Then the three together belong to a sheet that folds flat, with the sides $2\overline{\lambda_a}\lt_a$ and $2\lambda_a\lt_a$ \cite[Theorem~1.3]{Galashin}. The pairs $(\lambda,\lt)$ of orthogonal planes with these signs and turns form the \emph{ambient momentum amplituhedron} if, in addition, any two outer corners that are not neighbors are farther apart on the open sheet than on the folded one \cite[(1.19)--(1.20)]{Galashin}. The \emph{momentum amplituhedron} for given positive external data $(\Lambda,\Lt)$ is the set of all pairs $(C\cap\Lambda,\ C^\perp\cap\Lt)$ with $C\in\Gr_{\ge0}(k,n)$ \cite{DFLP}. The data are positive if $\Lt\in\Gr_{>0}(k+2,n)$ and $\Lambda^\perp\in\Gr_{>0}(k-2,n)$.

\paragraph{Critical points.} For $1\le m\le n$ let $C_m$ be spanned by the vectors with the entries $\prod_{j=1}^{m-1}\sin(t-\theta_{a+j})$, $a=1,\dots,n$, for all $t$. Galashin calls it a critical point, and shows that it lies in $\Gr_{>0}(m,n)$ \cite[Theorem~1.17]{GalashinC}. We use $C_k$, and two such points for angles that are moved by one place. Let $D\in\Gr(k-2,n)$ and $\Lt\in\Gr(k+2,n)$ be spanned, in the same way, by the vectors with the entries
\[
\sin(\theta_{a+k-1}-\theta_{a+1})\prod_{j=2}^{k-2}\sin(t-\theta_{a+j})\quad\text{for }D,\qquad\sin(\theta_{a+k}-\theta_a)\prod_{j=0}^{k}\sin(t-\theta_{a+j})\quad\text{for }\Lt .
\]
These are critical points with their columns multiplied by positive numbers, so they lie in $\Gr_{>0}(k-2,n)$ and $\Gr_{>0}(k+2,n)$. (For $k=2$ let $D=0$.) Let $\Lambda=D^\perp$.

\begin{theorem}[Critical points of the amplituhedron]\label{point}
\begin{parts}
\item $C_k$ contains $\lambda$ and is orthogonal to $\lt$. The sheet that belongs to $C_k$, $\lambda$ and $\lt$ is the critical sheet.
\item $(\lambda,\lt)$ lies in the ambient momentum amplituhedron.
\item $(\Lambda,\Lt)$ are positive external data, and the momentum amplituhedron map sends $C_k$ to $(\lambda,\lt)$. So $(\lambda,\lt)$ is a point of a momentum amplituhedron.
\item Let $z_a=(\lambda_a,\ x_{J_a}\lambda_a)\in\C^2=\R^4$. Then for all $a$ and $b$
\[
\det(z_a,z_{a+1},z_b,z_{b+1})=\sin(\theta_{a+k}-\theta_{a+1})\,\sin(\theta_{b+k}-\theta_{b+1})\;\Delta(I_{a+1},I_{b+1}) .
\]
The vectors $z_a$ are momentum twistors for $(\lambda,\lt)$. They form a point of the ambient amplituhedron in momentum twistor space.
\end{parts}
\end{theorem}
\begin{proof}
(a) The coefficient of $e^{i(k-1)t}$ in the entry $a$ of $C_k$ is $(2i)^{1-k}\,\overline{\lambda_a}$, and the coefficients of a curve lie in the complex span of its points. So $\lambda$ lies in $C_k$. For the other claim let $h_t(S)=\prod_{j\in S}e^{i\theta_j}\sin(t-\theta_j)$. This does not change if a label is raised by $n$. Since $e^{i\varphi}\sin(t-\varphi)=(e^{it}-e^{2i\varphi-it})/2i$,
\[
h_t(I_{a+1})-h_t(I_a)=i\,e^{-it}\;\lt_a\prod_{j\in J_a}\sin(t-\theta_j) .
\]
The sum over $a=1,\dots,n$ is $0$, so $\lt$ is orthogonal to $C_k$.

Galashin builds the sheet from numbers on the facets that solve a linear equation at each facet \cite[Section~1.7]{Galashin}. Here the white facet $K$ has the number $e^{i\alpha_K}$ and the black facet $L$ the number $ie^{i\alpha_L}$, where $\alpha_F$ is the sum of the angles $\theta_j$ over $j\in F$. For $p<q$ the crease from $K+p$ to $K+q$, with $L=K+p+q$, is
\[
v_q-v_p=2\;\overline{e^{i\alpha_K}}\cdot ie^{i\alpha_L}\cdot\sin(\theta_q-\theta_p)
\]
on the open sheet, and the same without the bar on the folded one. The last factor is the critical weight of this edge of the graph. Around each facet the creases add up to $0$, in $x$ and in $y$, and these are the linear equations. The solutions are determined by their values at the edge, and there the numbers are those of $\lambda$ and $\lt$ by \eqref{sides}. (All of this is up to signs that depend on the choice of the labels modulo $n$.)

(b) The angle from $\lambda_a$ to $\lambda_{a+1}$ is $\alpha_{a+1}-\alpha_a=\theta_{a+k}-\theta_{a+1}$. The angle from $\lt_a$ to $\lt_{a+1}$ is $\theta_{a+k+1}-\theta_a$, because the sines in $\lt$ are positive. Both lie between $0$ and $\pi$. Over one round they add up to $(k-1)\pi$ and to $(k+1)\pi$. The planes are orthogonal by (a). Two outer corners that are not neighbors are weakly separated and differ in at least two labels, so Theorem~\ref{weak}(b) gives the last condition.

(c) We use the operator $Q$ of \cite[(3.4)]{Galashin}. For a row $c$ of $n$ numbers, continued to all whole numbers with the same sign rule, it is
\[
(cQ)_a=\frac{c_{a-1}\langle a\,a{+}1\rangle-c_a\langle a{-}1\;a{+}1\rangle+c_{a+1}\langle a{-}1\,a\rangle}{\langle a{-}1\,a\rangle\,\langle a\,a{+}1\rangle} .
\]
As a matrix $Q$ is symmetric, and it sends $\lambda$ to $0$, because any three vectors in the plane satisfy this relation. For $k\ge3$ put $p=a$, $q=a+1$, $r=a+k-1$, $s=a+k$ and $S_j=\sin(t-\theta_j)$. Then
\[
S_pS_q\sin(\theta_s-\theta_q)-S_qS_r\sin(\theta_r+\theta_s-\theta_p-\theta_q)+S_rS_s\sin(\theta_r-\theta_p)=\sin(\theta_r-\theta_p)\sin(\theta_s-\theta_q)\sin(\theta_r-\theta_q) .
\]
Indeed the left side does not depend on $t$, and we can put $t=\theta_q$. After multiplication by $S_j$ for $a+2\le j\le a+k-2$, this says that $Q$ sends the vectors that span $C_k$ to those that span $D$. So $D=C_kQ$. For $k=2$ we have $C_2=\lambda$ and $C_2Q=0$. In both cases $\lambda$ is orthogonal to $D$, so $\lambda\subset\Lambda$. Next, the coefficient of $e^{i(k+1)t}$ in the vectors that span $\Lt$ is a multiple of $\overline{\lt}$, so $\lt\subset\Lt$, as in (a). With (a), $\lambda\subset C_k\cap\Lambda$ and $\lt\subset C_k^\perp\cap\Lt$. For positive data both intersections have dimension $2$ (\cite[Section~2.2]{DFLP}, \cite[Proposition~3.1]{Galashin}), so these are equalities. (For $k+2=n$ the space $\Lt$ is all of $\R^n$: at $t=\theta_{a-1}$ only the entry $a$ is not $0$.)

(d) For a set $S$ of labels let $M_S$ be the real linear map $\zeta\mapsto x_S\,\zeta-y_S\,\overline\zeta$. If $S=J_a+b$, then $y_S\,\overline{\lambda_a}=v_b\lambda_a$, and so $M_S(\lambda_a)=x_{J_a}\lambda_a$. Both $J_a$ and $J_{a+1}$ arise from $S=I_{a+1}$ by leaving out one label. Hence $z_a=(\lambda_a,M_S\lambda_a)$ and $z_{a+1}=(\lambda_{a+1},M_S\lambda_{a+1})$ with the same $S$. With $T=I_{b+1}$ the determinant is $\langle a\,a{+}1\rangle\,\langle b\,b{+}1\rangle\det(M_T-M_S)$. This is the formula, because $\zeta\mapsto u\zeta-w\overline\zeta$ has the determinant $\abs u^2-\abs w^2$.

By \eqref{sides}, $M_{I_{a+1}}-M_{I_a}$ sends $\zeta$ to $4i\,\langle\lambda_a,\zeta\rangle\,\lt_a$, where $\langle\lambda_a,\zeta\rangle$ is the determinant of $\lambda_a$ and $\zeta$. In the formula for $(cQ)_a$, the second row of $z$ has the entries $M_S\lambda_{a-1}$ and $M_S\lambda_a$ with $S=I_a$, and $M_T\lambda_{a+1}$ with $T=I_{a+1}$. With $M_S$ in all three places the result would be $0$. So $Q$ sends the two complex rows of $z$ to $0$ and to $4i\,\lt$. Take a real matrix with four rows that span the space of all rows which $Q$ sends into the plane $\lt$. Its columns are called momentum twistors of $(\lambda,\lt)$ \cite[Definition~3.7 and~(8.4)]{Galashin}. The four real rows of $z$ span this space, because $Q$ sends only the rows in the plane $\lambda$ to $0$. By (b) and \cite[Theorem~8.3]{Galashin}, they form a point of the ambient amplituhedron.
\end{proof}

So for critical points one set of angles gives everything: the point $C_k$ and, moved by one place in the two directions, the data on both sides of it.

Three remarks. First, for equally spaced points $v_j$ this is a cyclically symmetric point of the amplituhedron: the outline is a regular $n$-gon, and folded it goes around the unit circle in steps of the angle $2\pi k/n$. Second, these points form a small family. They have $n-1$ parameters, the angles up to a common shift, and the ambient momentum amplituhedron has dimension $4n-12$. Third, other bases of the two planes $\lambda$ and $\lt$, with the same orientation, change the sheet but not the point. So a point of the amplituhedron belongs to a critical sheet if, for some such bases, one of its sheets is a plabic tiling as in Section~\ref{sheetsec}, has all its facets in circles of radius $1$, and folds onto one such circle. By Proposition~\ref{radius} such a sheet comes from one unit vector for each label. These are in order around the circle, because this holds in every white facet, square moves preserve it, and any three labels share a white facet of some tiling.

Critical varieties exist for the other cells of $\Gr_{\ge0}(k,n)$ too. Here we treat only the largest cell.

\section{Energies that do not see the tiling}

A \emph{square move} replaces one corner of the sheet. If $Sab$, $Sbc$, $Scd$, $Sda$ and $Sac$ are in $\cC$, with $a,b,c,d$ in this order around the circle, it replaces $Sac$ by $Sbd$. (Here $Sab$ stands for $S+a+b$.) Such moves lead from any largest collection to any other \cite[Theorem~3.3]{OPS}. We look for quantities that all these sheets have in common.

Think of the corners of a facet as beads on its circle, which push their neighbors along the circle. Let two neighbors have the energy $P(u)$, where $u$ is half the angle of the arc between them. We call the push \emph{balanced} if $P(u)+P(\pi-u)=0$ for $0<u<\pi$. Then two beads alone on a circle feel nothing, because the pushes along the two arcs between them cancel. Examples are $\cot u$, $\cos u$, $-\log\tan(u/2)$ and $\int_0^u\log\sin t\,dt+\frac\pi2\log2$.

\begin{theorem}[A push that does not see the tiling]\label{push}
Let the push be balanced. Then the energy of a critical sheet depends on the angles and on $k$, but not on $\cC$. The white facets together have the energy
\[
W_k=\sum_{j=1}^{k}\,\sum_{a=1}^{n}P(\theta_{a+j}-\theta_a),
\]
and the black facets have the energy $W_{k-1}$.
\end{theorem}
\begin{proof}
Turn the circles of all facets of one color onto the unit circle, with the corner for the label $a$ at $v_a$. Each facet becomes a polygon in the circle. If we cut a polygon along a diagonal, the two pieces have two more arcs, $u$ and $\pi-u$, and $P(u)+P(\pi-u)=0$. So cutting costs nothing. A facet has the energy of the triangles into which it is cut, and a pair of corners without a facet has none.

\emph{Square moves.} The corner $Sac$ has the four neighbors $Sab$, $Sbc$, $Scd$ and $Sda$, and it lies in the white facets $S+a$ and $S+c$ and in the black facets $Sabc$ and $Sacd$. (In the facet $S+a$ the neighbors of $Sac$ are $Sab$ and $Sad$. A corner $Sax$ with $x$ strictly between $b$ and $c$ would not be weakly separated from $Sbc$. The other cases are alike.) So the move takes the triangle $bcd$ from the white facet $S+a$ and $dab$ from $S+c$, and it adds $cda$ to $S+b$ and $abc$ to $S+d$. On the circle, both pairs of triangles fill the quadrilateral $abcd$, cut along one diagonal or along the other. So the energy stays the same. In the black facets the same four triangles trade places.

\emph{The sums.} Let $B_k$ be the energy of the black facets. The circle of a black facet is turned by a half turn, and the two facets at a crease lie on different sides of it. So on the unit circle the arc between the two labels that is free of other corners is the same for both, and the crease adds the same $P(u)$ to $W_k$ and to $B_k$. The outer edge from $I_a$ to $I_{a+1}$ adds $P(\theta_{a+k}-\theta_a)$ to a white facet, or $P(\pi-(\theta_{a+k}-\theta_a))$ to a black one. So
\[
W_k-B_k=\sum_{a=1}^nP(\theta_{a+k}-\theta_a) .
\]
Now cut all black facets of a sheet of level $k+1$ into triangles, with corners $Sab$, $Sbc$ and $Sac$. There is a sheet of level $k$ whose white facets, cut into triangles, have the corners $Sa$, $Sb$ and $Sc$ instead \cite[Proposition~8.3]{GalashinC}. These triangles have the same arcs, so $B_{k+1}=W_k$. At level $1$ there is one white facet, with all points $v_j$ as its corners, and no black one. So $B_1=0$, and the formula follows from level to level.
\end{proof}

For the last example of a push, the energy of the black facets is, up to a constant, the potential that we used for critical angles in \cite{GuetzC}. There it can be read as the volume of ideal polyhedra in hyperbolic space, and cutting costs nothing because volumes add up.

\paragraph{An energy that one can see.} For $P(u)=\cos u$, a triangle has the energy $1+r$, where $r$ is the radius of its inscribed circle. This is Carnot's theorem for a triangle in a circle of radius $1$. So Theorem~\ref{push} has a picture (Figure~\ref{radii}). Cut all white facets into triangles, in any way, and lay the radii of their inscribed circles end to end. The length is $W_k-k(n-k-1)$ for every tiling and every cut. For the black facets it is $W_{k-1}-(k-1)(n-k)$. For a single polygon in a circle, this is known as the Japanese theorem \cite[p.~193]{Johnson}, \cite[pp.~24--26]{Honsberger}.

\begin{figure}[ht]\centering
\includegraphics[width=.86\linewidth]{radii}
\caption{Two sheets with $n=6$ and $k=2$ that differ by one square move: the corner $13$ is replaced by $24$. The white facets are cut into triangles. The radii of the six inscribed circles, laid end to end below, have the same total length.}\label{radii}
\end{figure}

\paragraph{Balance is needed.} For $n=6$ and $k=2$ take the outer corners and $13$, $14$, $15$, and replace $14$ by $35$. The white facet with the label $4$ vanishes, and the energy of the white facets changes by $-P(u)-P(\pi-u)$, with $u=\theta_4-\theta_1$. Here $u$ can be any number between $0$ and $\pi$. So the push must be balanced.

\section{A layout without tension}\label{qcrs}

We met these sheets through a way to draw relations, quantum clone radial shells \cite{primer}. There, an entity gets one copy for every role it plays. Its copies are pulled together, and each copy is held at distance $1$ from the thing it plays a role in, its stage. What cannot be satisfied is left as tension. Let the corners of a plabic tiling be the entities, and let each corner play a role in the facets around it. Proposition~\ref{radius} says which drawings in the plane have no tension: apart from the degenerate ones that it leaves out, they are given by one unit vector for each label. The critical sheets are those where these vectors are in order around the circle. Folded, all their stages lie on one point, and all shells are the same circle. By Theorem~\ref{unfold}, the sheet can open from there through four dimensions without any tension on the way. Suppose that in addition any two corners repel each other, with an energy that falls with their distance. Then by Theorem~\ref{weak} the energy falls all along this way.

\section{What is known, and what is open}

The tiling, its convex outline and the square moves are from \cite{OPS}. Graphs whose facets are inscribed in circles of one size go back to Kenyon's critical dimers \cite{Kenyon,KS}, and Galashin's critical varieties \cite{GalashinC} are built on them. Sheets that fold flat are studied in connection with dimers in \cite{KLRR,CLR}. The step from a sheet to the amplituhedron is Galashin's \cite{Galashin}. That folding a convex sheet never takes two of its points farther apart is noted in \cite{CLR} and \cite{Galashin}, and Galashin shows it for any two corners of a large class of sheets that need not be convex \cite[Corollary~6.21]{Galashin}. The step from $C_k$ to $D$ is called T-duality. It consists of two steps of one kind \cite[Section~4]{GalashinII}, and Galashin shows that one such step takes critical points to dual critical ones with the same angles \cite[Section~8.4]{GalashinC}. So $D=C_kQ$ is close to what is shown there.

Theorem~\ref{spread} is a known equation for a known family of solutions. What we have not found elsewhere is its reading as equal spread, weak separation as an exact rule about distances, the critical points as points of the amplituhedron with data from the same angles, and Theorem~\ref{push} for pushes other than the last example.

One question is open. Many sheets have the same outline. For most outlines, none of these sheets has all its facets in circles of one size. Which of them comes closest?

\section*{A note on process}\addcontentsline{toc}{section}{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The numerical checks that come with this paper illustrate the statements and enter no proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\end{document}